\documentclass[11pt,letterpaper]{article}
\usepackage[T1,OT1]{fontenc}
\ifdefined\pdfmapfile\pdfmapfile{+lm-ec.map}\fi
\newcommand{\Polish}[1]{{\fontencoding{T1}\fontfamily{lmr}\selectfont #1}}
\usepackage[margin=1.05in,headheight=14pt,headsep=16pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Counterexamples to Kalai's upper bound conjecture for Witt spaces},pdfauthor={Tom Light}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{corollary}{Corollary}
\newcommand{\lk}{\operatorname{lk}}
\newcommand{\IH}{I^{\bar m}H}
\newcommand{\bd}{\partial}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Cyc}{\mathcal C}
\title{\bfseries Counterexamples to Kalai's upper bound\\conjecture for Witt spaces}
\author{Tom Light}
\date{}
\begin{document}
\maketitle
\vspace{-1.5em}
\begin{abstract}
We disprove both parts of Kalai's Conjecture 2.1 (2000) for Witt spaces. We construct a compact oriented normal four-dimensional Witt space with vanishing middle intersection homology and a single singularity with link $S^2\times S^1$. Its triangulation and the boundary of the cyclic $5$-polytope on 11 vertices both have 55 edges, but the triangulation has 140 triangles and 62 facets compared with 130 and 56, respectively. The ten extra triangles rule out the proposed monomial inclusion in degree three and violate the strong upper bound at fixed edge count. Among normal counterexamples to the face-number bound, this example has minimum dimension and, in that dimension, the fewest vertices. For every $g\ge1$ and $n\ge6g+5$ we obtain normal examples on $n$ vertices exceeding the cyclic facet count by $6g$. Without normality, the maximum facet count in dimension $d-1$ is asymptotic to $\frac{2}{d}\binom{n}{d-1}$ for fixed $d\ge3$.
\end{abstract}

\section{The conjecture and the example}
Write $\Cyc_d(n)$ for the boundary of the cyclic $d$-polytope on $n$ vertices. A simplicial pseudomanifold is pure, with each ridge in exactly two facets. We also require that the facets be connected through ridges. It is normal if the link of each face of codimension at least two is connected.

Use rational intersection homology for the lower-middle perversity $\bar m(c)=\lfloor(c-2)/2\rfloor$ at codimension $c\ge2$. For an oriented pseudomanifold the Witt condition requires $\IH_j(L)=0$ for links $L$ of dimension $2j$ at singular strata of odd codimension $2j+1$, $j\ge1$. For simplicial strata it suffices to check all such face links. Ridges are regular and their zero-dimensional links impose no vanishing condition. Kalai's face-number conjecture \cite{gafa,kalai,blog}, as stated in Novik's ICM report \cite[Conjecture 5.1]{icm}, predicts that a $(d-1)$-dimensional Witt space triangulated on $n$ vertices satisfies
\[
 f_i\le f_i(\Cyc_d(n)),\qquad 1\le i\le d-1,
\]
under the additional hypothesis $\IH_{(d-1)/2}=0$ when $d-1$ is even.

\begin{theorem}\label{eleven}
There is a compact oriented normal Witt space $Y$ with $\IH_2(Y)=0$ and a simplicial triangulation with
\[
 (f_0,f_1,f_2,f_3,f_4)=(11,55,140,155,62).
\]
Its only singularity is a vertex with link homeomorphic to $S^2\times S^1$.
\end{theorem}
By Gale's evenness criterion $f_4(\Cyc_5(n))=(n-3)(n-4)$. At $n=11$ this gives $56<62$. Section~\ref{both} shows that the same triangulation refutes both parts of Kalai's original Conjecture~2.1 \cite{gafa}.
\newpage

\section{The topology of a capped manifold}
For the intersection homology arguments we use the PL chain model of Goresky and MacPherson \cite{gm}. A $j$-chain must meet the codimension-$c$ filtration subset of the stratification in dimension at most $j-c+\bar m(c)$, and its boundary must satisfy the corresponding condition in degree $j-1$. The theory for this perversity is independent of the stratification \cite[Theorems 5.4.2 and 5.5.1]{friedman}. In particular, on a PL manifold one obtains ordinary homology.

Let $W$ be a compact connected oriented PL $4$-manifold with nonempty connected boundary $L$ and form the simplicial complex
\[
 X=W\cup_L (o*L),
\]
where $o$ is a new vertex and $*$ denotes join. Away from $o$ this is a PL manifold, as seen by using a collar of $L$. The orientation extends across that collar and determines a coherent orientation of the facets. The only possible singular stratum is $o$, of codimension four. In particular the Witt condition holds. The link of $o$ is connected and all other positive-dimensional proper links are PL spheres, so $X$ is normal.

\begin{lemma}\label{cap}
If $H_2(L;\Q)\to H_2(W;\Q)$ is surjective then $\IH_2(X)=0$.
\end{lemma}
\begin{proof}
Use the stratification with $o$ as sole exceptional point. Since $\bar m(4)=1$, every allowable $2$-cycle avoids $o$. In $X\setminus\{o\}$ the cycle is homologous to one in $W$, by retraction along the cone collar. Surjectivity makes it homologous there to a cycle on $L$. Coning this last cycle to $o$ gives an allowable $3$-chain, since $3-4+\bar m(4)=0$, and its boundary avoids $o$. This proves the lemma.
\end{proof}

Take $W=B(2,5)$ in the construction of Klee and Novik \cite[Theorem 1.2]{kn}. For clarity, label the vertices of the boundary of the five-dimensional cross polytope by $\{\pm1,\ldots,\pm5\}$. Its facets correspond to binary words of length five, with bit $0$ selecting $i$ and bit $1$ selecting $-i$ at position $i$. The facets of $W$ are the words with at most two changes between consecutive bits.

Klee and Novik prove that $W$ is a combinatorial manifold with boundary $L$ homeomorphic to $S^2\times S^1$, and that the complementary facet complex $W'$ is isomorphic to $B(1,5)$. Orient $W$ as a full-dimensional submanifold of the cross-polytope boundary. The intersection $W\cap W'$ is $L$, since the link of each interior face of $W$ fills its ambient sphere link. Hence the Mayer--Vietoris sequence for $S^4=W\cup W'$ contains
\[
 H_2(L;\Q)\longrightarrow H_2(W;\Q)\oplus H_2(W';\Q)
 \longrightarrow H_2(S^4;\Q)=0.
\]
Projection onto the first summand supplies the hypothesis of Lemma~\ref{cap}. This argument needs no identification of the homeomorphism type of $W$.

\paragraph{An explicit generator.}
The two facets $01010$ and $11010$ share the tetrahedron $T=\{-2,3,-4,5\}$. Its boundary belongs to $L$ since $W$ contains every admissible triangle, as checked below. The facet adjacency graph of $W'$ is the cycle
\[
\scriptstyle 01010,\ 11010,\ 10010,\ 10110,\ 10100,\ 10101,\ 00101,\ 01101,\ 01001,\ 01011.
\]
If $\bd T=\bd C$ for a $3$-chain in $W$, then $T-C$ bounds a $4$-chain in $S^4$. With coherent orientations its coefficients on $W'$ must agree along every edge of this cycle except the first, where they must differ. This is impossible. Similarly every $3$-cycle in $W$ bounds in $W$, by subtracting a multiple of the fundamental cycle from a filling in $S^4$ to make its constant coefficient on $W'$ zero. Since $W$ contains the full $2$-skeleton of this sphere, $H_1(W)=0$. As $H_4(W)=0$ and $\chi(W)=2$ below, $\bd T$ generates $H_2(W;\Q)$.
\newpage

\section{Five new edges}
Here are direct checks of the needed manifold and graph properties. The word condition is equivalent to at most two changes in the cyclic word. Rotation and bit complementation thus act transitively on signed vertices. In the link of $+1$, the tetrahedra correspond to intervals of minus signs in positions $2$ through $5$, including the empty interval. Start with the empty interval and then take intervals in order of increasing size, breaking ties arbitrarily. Each new tetrahedron meets the preceding union in the one or two triangles obtained by dropping an endpoint of the interval. Indeed, each such deletion shortens the interval, and a different interval no longer than the current one must miss an endpoint. Each attachment is along a disk in the boundary, since these triangles have just two possible cofacets in the ambient cross-polytope link. Hence each vertex link is a PL $3$-ball.

Every nonopposite pair and every admissible triple occur in $W$ by filling in unspecified bits without extra changes. Likewise every admissible pair lies in $W'$. In a cyclic word with exactly one adjacent equality, put that equality on one or the other of the two arcs between the prescribed positions to realize either relative parity. Global complementation gives the required signs. Thus $L$ contains all forty edges between nonopposite vertices.

Since $L$ is a closed $3$-manifold, ridge incidence and Euler's relation give $f_3(L)=f_1(L)-f_0(L)=30$. There are
\[
 2\left(\binom40+\binom41+\binom42\right)=22
\]
facets of $W$. It follows that $X$ has 52 facets, and the only missing edges are the five antipodal pairs.

\begin{proof}[Proof of Theorem~\ref{eleven}]
In the following array the two facets in row $i$ differ just at position $i$.
\[
\begin{array}{c|cc}
 i &\text{first word}&\text{second word}\\ \hline
 1&00000&10000\\
 2&00100&01100\\
 3&00010&00110\\
 4&11100&11110\\
 5&11000&11001
\end{array}
\]
All ten words are distinct and have at most two changes. In row $i$ let $R_i$ denote the common tetrahedron and $E_i=\{i,-i\}$. We identify a set of vertices with the simplex it spans when writing a join. Replace
\[
 R_i*\bd E_i\qquad\text{by}\qquad \bd R_i*E_i .
\]
The first complex consists of the two listed facets and their faces. The second consists of four facets. This is a valid bistellar move whenever $E_i$ is missing and the listed facets are present. Indeed, the two balls have the same boundary $\bd R_i*\bd E_i$, the old interior ridge has just the two indicated cofacets, and all new interior faces contain the missing edge.

Each earlier move adds just its own edge and removes just its two listed facets, so the moves are valid in sequence. They preserve the PL space by a homeomorphism fixed on the common boundary. They leave the entire closed star of $o$ unchanged. Thus the resulting complex $Y$ retains all the asserted topological properties.

The graph of $Y$ is complete and $f_4(Y)=52+5\cdot2=62$. Ridge incidence gives $2f_3=5f_4$. The face counts of $W$ are $(10,40,80,70,22)$ by the triple count and ridge incidence. Thus $\chi(W)=2$ and $\chi(Y)=\chi(X)=3$. Euler's relation gives $f_2=140$.
\end{proof}

\newpage
\section{Both parts of Kalai's Conjecture 2.1}\label{both}

\begin{corollary}
The triangulation $K$ of $Y$ in Theorem~\ref{eleven} is a counterexample to both the monomial inclusion in part~\textup{(i)} and the strong upper bound in part~\textup{(ii)} of Kalai's Conjecture~2.1 \cite{gafa}.
\end{corollary}

\begin{proof}
By Theorem~\ref{eleven}, $|K|$ is a compact oriented normal Witt space of dimension four with $\IH_2(|K|)=0$. Thus the topological hypotheses of both parts hold.

Let $C=\Cyc_5(11)$. The cyclic polytope is $2$-neighborly, so $f_1(C)=\binom{11}{2}=55$. Its boundary has $56$ facets and hence $5\cdot56/2=140$ tetrahedra. Since $|C|$ is a $4$-sphere, Euler's relation gives $f_2(C)=2-11+55+140-56=130$. We obtain
\[
\begin{aligned}
 f(K)&=(11,55,140,155,62),\\
 f(C)&=(11,55,130,140,56).
\end{aligned}
\]
In particular, the first difference occurs at triangles.

\paragraph{Part (i).}
In Kalai's notation \cite[Sections 2.2 and 2.3.1]{gafa}, $\operatorname{GIN}(D)$ denotes the monomial basis of the Stanley--Reisner ring in generic linear coordinates. For $D=K$ or $C$, write
\[
 R(D)=\Q[x_1,\ldots,x_{11}]/I_D,
\]
where $I_D$ is the monomial ideal generated by the squarefree monomials supported on nonfaces. The number of degree-three elements of the basis is $\dim_{\Q} R(D)_3$, which we may compute in the original vertex coordinates. A monomial survives precisely when its support is a face. There is one cube $x_i^3$ per vertex, two monomials $x_i^2x_j$ and $x_ix_j^2$ per edge, and one squarefree cubic $x_ix_jx_k$ per triangle. Hence
\[
 \bigl|\operatorname{GIN}(D)_3\bigr|=f_0(D)+2f_1(D)+f_2(D).
\]
The proposed inclusion $\operatorname{GIN}(K)\subseteq\operatorname{GIN}(C)$ would imply
\[
 261=11+2\cdot55+140\ \le\ 11+2\cdot55+130=251,
\]
a contradiction.

\paragraph{Part (ii).}
Realize the vertices of $K$ as the standard basis vectors of $\mathbb R^{11}$. The resulting simplices intersect along common faces or are disjoint, so $K$ is a polyhedral complex. Apply the proposed strong upper bound \cite[Section 2.1.3]{gafa} with $k=1$. Since $f_1(K)=f_1(C)=55$, it would give $f_2(K)\le f_2(C)=130$. But $K$ has $140$ triangles. Thus the bound fails already for simplicial complexes in the stated class.
\end{proof}

\newpage
\section{Minimality with normality}

Identify two points of an oriented $2$-sphere. The resulting pinched sphere admits seven-vertex triangulations \cite{datta,dn}. It is oriented and its only singularity has codimension two, so it satisfies the Witt condition. Its normalization is $S^2$, and $\IH_1=0$ \cite[Example 4.1.10 and Table 4.3]{brass}. Since $\chi=1$ and $3f_2=2f_1$, we obtain $f_2=2n-2>2n-4=f_2(\Cyc_3(n))$. Thus this classical example already violates the bound if disconnected links are permitted. The link at the identified point consists of two disjoint circles. Theorem~\ref{eleven} shows that requiring normality does not restore the bound.
In Theorem~\ref{eleven}, $\IH_2=0$ in fact holds over every field, since the Mayer--Vietoris and cone arguments work over every field.

\begin{theorem}\label{minimal}
Among compact oriented normal simplicial pseudomanifolds subject to the hypotheses of the Witt upper bound conjecture, the first dimension where the bound can fail is four. In dimension four at least eleven vertices are needed.
\end{theorem}
\begin{proof}
A connected closed one-dimensional pseudomanifold is a cycle. A normal closed two-dimensional pseudomanifold is a surface. If oriented with vanishing middle intersection homology, that surface is a sphere. These spaces satisfy the corresponding cyclic bounds.

In dimension three each vertex link is a connected oriented closed surface, by normality and the induced orientation on links. Its middle homology vanishes by the Witt condition. Thus all these links are spheres. On the resulting closed $3$-manifold one has $f_2=2f_3$ and $f_3=f_1-n$. Since $f_1\le\binom n2$ and $\Cyc_4(n)$ has complete graph, the bounds follow.

In dimension four each edge link is again a connected oriented closed surface with vanishing first homology, hence a sphere. This makes every vertex link a connected closed orientable combinatorial $3$-manifold. If $n\le10$, each such link has at most nine vertices and is a PL sphere. Indeed, the only nonspherical combinatorial $3$-manifold on nine vertices triangulates the nonorientable twisted $S^2$-bundle over $S^1$ \cite[Theorem 2]{bd}. Links with fewer vertices can first be subdivided to have nine.

The ambient space is therefore a closed oriented PL $4$-manifold and ordinary $H_2$ vanishes. Poincar\'e duality yields $\chi=2-2b_1\le2$. From ridge incidence and summing Euler's relation over vertex links we get
\[
 2f_3=5f_4,\qquad 2f_1-3f_2+4f_3-5f_4=0.
\]
Together with Euler's relation for the whole manifold these give
\[
 f_4=2f_1-6n+6\chi,\qquad f_2=4f_1-10n+10\chi .
\]
Substituting $f_1=\binom n2$ and $\chi=2$ gives the bounds attained on $\Cyc_5(n)$. This proves minimality in light of Theorem~\ref{eleven}.
\end{proof}

The orientability condition is essential in the nine-vertex argument. It follows on each link by inducing orientations from the coherently oriented facets containing the face, after fixing an order on the vertices of that face.
\newpage

\section{Normal examples with growing excess}
We next keep the graph complete while taking connected sums. Write $c(n)=(n-3)(n-4)$ and call $f_4-c(n)$ the facet excess. All spaces in this section are oriented normal four-dimensional pseudomanifolds with only isolated singular vertices.

\begin{theorem}\label{many}
For all $g\ge1$ and $n\ge6g+5$ there is such a Witt space with $\IH_2=0$, a complete graph on $n$ vertices, and
\[
 f_4=c(n)+6g .
\]
It has exactly $g$ singular vertices, each with link PL homeomorphic to $L$.
\end{theorem}

A spanning polygon in the link of an edge $\rho$ means a triangulated disk $D\subseteq\lk(\rho)$ whose boundary passes through every vertex outside $\rho$ exactly once. Its interior contains no vertices. A triangle $\tau$ is called universal here if its link is a circle passing through every vertex outside $\tau$.

\begin{lemma}\label{grow}
Suppose the graph is complete and the link of an edge $\rho$ contains a spanning polygon. One may add a vertex, preserving completeness, PL type and facet excess, so that a triangle containing $\rho$ becomes universal. This operation can be repeated.
\end{lemma}
\begin{proof}
Replace the $4$-ball $\rho*D$ by the cone with a new vertex $w$ over its boundary
\[
 (\bd\rho*D)\ \cup\ (\rho*\bd D).
\]
Every edge of the ball belongs to this boundary. Each interior face is regular in the ambient space, since the singularities are isolated vertices and all vertices of the ball lie on its boundary. The link of an interior face in the ball therefore fills its ambient link, so the replacement intersects the retained facets precisely in the boundary. The usual PL identification relative to the boundary preserves the PL type, and the new vertex is joined to every old vertex.

For $n$ old vertices the polygon has $n-2$ boundary edges and $n-4$ triangles. We remove $n-4$ facets and add $2(n-4)+(n-2)$, a gain of $2n-6=c(n+1)-c(n)$. The triangle $\rho\cup\{w\}$ has link $\bd D$.

Conversely, given a universal triangle $\rho\cup\{s\}$, take the disk $s*\lk(\rho\cup\{s\})$ in $\lk(\rho)$. The subcomplex generated by all but one of its triangles is a spanning polygon. Its boundary replaces a single edge of the link circle by the two-edge path through $s$.
\end{proof}
\newpage

\begin{lemma}\label{combine}
Suppose two such spaces have complete graphs and universal triangles on regular vertices. In each link circle choose an edge with regular endpoints. There is a triangulation of their connected sum at regular points, on $n_1+n_2-5$ vertices, with complete graph and facet excess the sum of the original excesses.
\end{lemma}
\begin{proof}
For each space remove the facet formed by the universal triangle and the chosen edge, retaining its boundary. Glue these boundaries so that the triangles match and the chosen edges match. Choose the orientations compatibly. Write the common triangle as $\rho\cup\{s\}$ where $\rho$ is an edge, and the chosen edge as $\{a,b\}$. The new link of $\rho\cup\{s\}$ is the circle
\[
 C=(a,x_1,\ldots,x_p,b,y_q,\ldots,y_1),
 \qquad p=n_1-5,\quad q=n_2-5.
\]
The $x$ and $y$ vertices are the two disjoint sets of unglued vertices. The only missing edges are $x_i y_j$.

In the link of $\rho$ consider the disk $s*C$. A diagonal flip in this disk that inserts an edge missing in the whole complex is realized by a $2$-to-$4$ bistellar move. Indeed, if the old diagonal is $uv$ and the two opposite vertices are $z,t$, the ridge $\rho\cup\{u,v\}$ has exactly those two opposite vertices. The replacement of Section~3 induces the indicated flip in $\lk(\rho)$.

First flip the edge $sa$ to $x_1y_1$. Then for $i=1,\ldots,p-1$ flip $sx_i$ to $x_{i+1}y_1$. This produces triangles $x_ix_{i+1}y_1$ for $1\le i<p$, and $sx_py_1$. Next for $j=2,\ldots,q$ do the following.
\begin{enumerate}
\item Flip $sy_{j-1}$ to $x_py_j$, using triangles $sx_py_{j-1}$ and $sy_{j-1}y_j$.
\item For $i=p-1,p-2,\ldots,1$, flip $x_{i+1}y_{j-1}$ to $x_i y_j$. The triangles are $x_ix_{i+1}y_{j-1}$ and $x_{i+1}y_{j-1}y_j$. The second is supplied by the preceding flip.
\end{enumerate}
This leaves triangles $x_ix_{i+1}y_j$ and $sx_py_j$ for the next pass. Each requested edge is new, and all old edges remain in the ambient graph, even when they disappear from the link. The $pq$ moves complete the graph. 

The connected sum removes two facets and the moves add $2pq$. The identity $c(n_1+n_2-5)=c(n_1)+c(n_2)-2+2pq$ gives the claim.
\end{proof}
\newpage

\begin{proof}[Proof of Theorem~\ref{many}]
First make two additional $3$-to-$3$ bistellar moves on $Y$. In each row below replace $P*\bd Q$ by $\bd P*Q$.
\[
 \begin{array}{c|c}
 P&Q\\\hline
 \{-3,-2,-1\}&\{-5,-4,4\}\\
 \{2,3,4\}&\{-5,-1,1\}
 \end{array}
\]
In each case $\lk(P)=\bd Q$ and $Q$ is absent. These checks follow by listing the facets in Section~3 containing $P$ or $Q$. In the first row the three extensions of $P$ are by $\{-5,4\}$, $\{-4,4\}$ and $\{-5,-4\}$. In the second row they are by $\{-5,1\}$, $\{-5,-1\}$ and $\{-1,1\}$. The first move has no effect on the second check. These moves preserve the graph and all face counts.

Denote the modified space by $Y^*$ and put $\rho=\{-1,4\}$, $s=-5$ and $w=5$. Directly from the facets, the links of two triangles are the following circles.
\[
\begin{aligned}
 \lk_{Y^*}(\rho\cup\{s\})&=(-2,w,3,1,2,o,-3,-4),\\
 \lk_{Y^*}(\rho\cup\{w\})&=(-2,s,3,1,2,o,-3,-4).
\end{aligned}
\]
In particular, both triangles are universal.

Start with $Y^*$. Suppose the current example has $6g+5$ vertices and a universal triangle on regular vertices. Its link circle has $6g+2$ vertices, so at least one edge has both endpoints regular. Apply Lemma~\ref{combine} with a fresh copy of $Y^*$ as the second space, matching its first displayed triangle with the current universal triangle. On that copy use $a=-4$ and $b=-2$, so $y_q=w$.

The triangle $\rho\cup\{w\}$ is universal in the result. Indeed, just after gluing it retains its entire old link since $w$ is outside the gluing facet. In $\lk(\rho)$ no diagonal removed in the prescribed sequence is incident to $y_q$. All edges $x_i y_q$ are inserted. Thus $\rho\cup\{w\}$ acquires every additional vertex in its link and loses none. It consists of regular vertices. Each repetition increases the vertex count and the excess by six, and Lemma~\ref{grow} supplies every larger vertex count.

All connected sums take place in the regular part. The singular points retain their PL links, and each insertion or flip is a PL replacement relative to the boundary. In the original punctured space $X\setminus\{o\}$ the second homology is generated by cycles in an arbitrarily small punctured neighborhood of $o$, by the surjectivity in Section~2. This property for the union of the singular neighborhoods is preserved by connected sum at regular points. Removing an open regular $4$-ball does not change $H_2$, and Mayer--Vietoris across the gluing $3$-sphere gives the direct sum on $H_2$. Every allowable $2$-cycle therefore bounds as in Lemma~\ref{cap}. This proves the global vanishing and the theorem.
\end{proof}

In particular, at a fixed large vertex count $n$ the excess for normal examples can be at least $6\lfloor(n-5)/6\rfloor$. The next section drops normality and addresses a different extremal question.
\newpage
\section{The extremal order without normality}
Here a pseudomanifold may have disconnected links. Its facets are still connected through ridges. We keep orientation, the Witt condition and, in even dimensions, global middle vanishing.

\begin{theorem}\label{asym}
Fix $d\ge3$. For this class the maximum number of facets on $n$ vertices is asymptotic to $\frac2d\binom n{d-1}$. The same asymptotic holds if the normalization must be a PL sphere.
\end{theorem}

We explain the intersection homology issue first. Suppose a simplicial map from a closed PL $D$-manifold $M$ onto a complex $Z$ is injective on each simplex and bijective on facets and ridges. Assume $D\ge2$. The map is an isomorphism off the respective $(D-2)$-skeleta, and identifies only faces of codimension at least two. This gives the normalization, since the regular sheets in a small neighborhood of each point correspond exactly to its preimages. Indeed, sufficiently small disjoint neighborhoods of those preimages remain connected off their $(D-2)$-skeleta, and the regular sheets cannot cross between them. For the skeletal filtrations the map induces an isomorphism on lower-middle intersection homology \cite[Theorem 6.6.6]{banagl}.

Here is the PL chain argument. An allowable geometric $j$-chain meets the $(D-2)$-skeleton in dimension at most $j-2$. Lift the part outside this skeleton and take the closures of the lifted pieces with the same coefficients. This procedure is finite and PL, as one sees after subdividing into pieces in the original simplices. Every inverse branch preserves dimension on its simplex, so the same support estimates hold in each codimension. Away from the skeleton the boundary lifts as well. No additional $(j-1)$-dimensional boundary chain can lie in the inverse image of the exceptional set, which has dimension at most $j-2$ within the lifted support. Conversely one can push chains forward, and the same estimates apply. These procedures are inverse on allowable chains, also for a disjoint union of manifolds upstairs. In particular the intersection homology downstairs is the ordinary homology of $M$.

The same argument applies to a link in $Z$ of dimension at least two. Its source is the disjoint union of the links of all faces of $M$ mapping onto the given face. Each target link facet or ridge corresponds to an ambient facet or ridge containing the given face. The unique preimage of that ambient simplex contains a unique lifting of the face, so the induced map on these links again has the required bijections. All source links are PL spheres. Thus every positive even-dimensional proper link has vanishing middle intersection homology. If $M$ itself is a sphere, global middle vanishing holds as well. Orientation is transported through the facet and ridge bijections.
\newpage
\begin{proof}[Proof of Theorem~\ref{asym}]
In every simplicial pseudomanifold the identity $d f_{d-1}=2f_{d-2}$ gives the upper bound $2\binom n{d-1}/d$.

For the lower bound let $M_N$ be the boundary of the stacked $d$-ball on $[N]$ whose facets are the windows
\[
 \{i,i+1,\ldots,i+d\},\qquad 1\le i\le N-d.
\]
Each new window stacks on a boundary facet of the preceding one. The sphere $M_N$ has $(d+1)+(N-d-1)(d-1)$ facets and every face lies in an interval of length at most $d$ in the sense of maximum minus minimum.

Set $r=d-1$. Consider the $r$-uniform hypergraph $H_N$ of ridges of $M_N$. Its number of edges is
\[
 m_N=\tfrac d2\bigl((d+1)+(N-d-1)(d-1)\bigr).
\]
It has bounded maximum degree for fixed $d$ by the window condition. The family is also fragmentable. For any $\delta>0$ one can remove at most $\delta N$ vertices leaving components of bounded size depending only on $\delta,d$. Indeed, periodically remove $d$ consecutive vertices after each run of $\lceil d/\delta\rceil$ retained vertices. No ridge spans such a gap.

By the harmonious coloring theorem of \Polish{D\k{e}bski}, Lonc and \Polish{Rz\k{a}\.{z}ewski} \cite{dlr}, the vertices admit a coloring with at most $(1+o(1))(r!\,m_N)^{1/r}$ colors in which all vertices of each ridge have different colors and distinct ridges have distinct sets of colors.

Fix $\epsilon\in(0,1)$. For large $n$ take $N$ maximal subject to
\[
 m_N\le (1-\epsilon)\binom nr.
\]
Then $m_N=(1-\epsilon)\binom nr+O_d(1)$, the coloring uses at most $n$ colors, and $N\ge n$. Split color classes if necessary to use exactly $n$ colors. This preserves both coloring conditions. Every pair of vertices in a facet belongs to one of its ridges since $r\ge2$, so the coloring is injective on every simplex.

Take the complex generated by the images of the facets. Distinct facets have distinct images, since their ridge images determine the original ridges. Each ridge has its original two cofacets and the connected dual graph is unchanged. The chain argument applies to this map and all required links. The number of facets is $2m_N/d$. Taking $n\to\infty$ and then $\epsilon\downarrow0$ proves the theorem.
\end{proof}

The cyclic facet count has order $n^{\lfloor d/2\rfloor}$, so the examples of Theorem~\ref{asym} violate it by an unbounded factor. This estimate concerns the class allowing disconnected links. The counterexample in Theorem~\ref{eleven} and the family in Theorem~\ref{many} satisfy normality throughout.
\newpage
\paragraph{Finite verification.}
The accompanying script \texttt{Witt\_Upper\_Bound\_Check.py} enumerates $W$, $L$ and the five replacements. It checks the two subsequent moves and the displayed link circles in $Y^*$. It also performs the connected sums and edge insertions for $1\le g\le8$ and three additional vertex insertions at each of those sizes. These finite tests supplement the proofs.

As an independent check on the middle group, delete the open star of the cone point from $X$ and $Y$, obtaining triangulations $W_0=W$ and $W_5$ with boundary $L$. Use simplicial chains over $\Q$, orienting faces by increasing vertex order. The script finds a basis of $Z_2(L)=\ker\partial_2^L$ by column reduction and includes those columns in $C_2(W_i)$. The resulting ranks are
\[
\begin{array}{c|rrrr|r|r}
 i & \operatorname{rank}\partial_1 & \operatorname{rank}\partial_2 &
 \operatorname{rank}\partial_3 & \operatorname{rank}\partial_4 &
 \dim Z_2(W_i) & \operatorname{rank}[\partial_3^{W_i},Z_2(L)]\\\hline
 0&9&31&48&22&49&49\\
 5&9&36&63&32&64&64
\end{array}
\]
Thus the boundary cycles span modulo $3$-boundaries in both cases. Each inclusion on $H_2$ has rank one. This check verifies the surjectivity used in Lemma~\ref{cap} directly from the facet list.

\par\smallskip
For an independent integer calculation, \texttt{Witt\_Integer\_Check.py} uses unit pivots and the single cycle $\bd T$ of Section~2. Both scripts use only the Python standard library. They test all $32$ subsets of the five moves. The files \texttt{Witt\_Facets.csv} and \texttt{Witt\_Subsets.csv} list the oriented facets of $Y$ and the counts and ranks for each subset.

\paragraph{Use of AI.}
ChatGPT was used to develop the constructions and proofs, draft the manuscript, and write and run the verification scripts. Parts of the work have been checked and understood by a human.


\begingroup\small
\begin{thebibliography}{99}
\setlength{\itemsep}{.25em}
\bibitem{bd} B. Bagchi and B. Datta.
\href{https://arxiv.org/abs/math/0610825}{Uniqueness of Walkup's 9-vertex 3-dimensional Klein bottle}. \emph{Discrete Math.} 308 (2008).
\bibitem{banagl} M. Banagl. \emph{Topological Invariants of Stratified Spaces}. Springer, 2007. Section 6.6.
\bibitem{brass} J.-P. Brasselet. \href{https://library.impa.br/cbm/27CBM/27CBM_10.pdf}{\emph{Introduction to Intersection Homology and Perverse Sheaves}}. IMPA, 2009.
\bibitem{datta} B. Datta. Two dimensional weak pseudomanifolds on seven vertices. \emph{Bol. Soc. Mat. Mexicana} (3) 5 (1999), 419--426.
\bibitem{dn} B. Datta and N. Nilakantan. Two-dimensional weak pseudomanifolds on eight vertices. \emph{Proc. Indian Acad. Sci. Math. Sci.} 112 (2002), 257--281.
\bibitem{dlr} M. \Polish{D\k{e}bski}, Z. Lonc and P. \Polish{Rz\k{a}\.{z}ewski}.
\href{https://doi.org/10.1016/j.ejc.2017.06.013}{Harmonious and achromatic colorings of fragmentable hypergraphs}.
\emph{European J. Combin.} 66 (2017), 60--80. See also \href{https://eurocomb2015.w.uib.no/files/2015/08/endm1920.pdf}{Theorem 2.1 of the conference version}.
\bibitem{friedman} G. Friedman. \href{https://faculty.tcu.edu/gfriedman/IHbook.pdf}{\emph{Singular Intersection Homology}}. Cambridge University Press, 2020.
\bibitem{gm} M. Goresky and R. MacPherson. Intersection homology theory.
\emph{Topology} 19 (1980), 135--162.
\bibitem{gafa} G. Kalai. \href{https://www.ma.huji.ac.il/~kalai/VIS.pdf}{Combinatorics with a geometric flavor}. \emph{Geom. Funct. Anal.} Special Volume, Part II (2000), 742--791. See Section 2.3.1, Conjecture 2.1.
\bibitem{kalai} G. Kalai. Algebraic shifting. In \emph{Computational Commutative Algebra and Combinatorics}, Adv. Stud. Pure Math. 33 (2002), 121--163.
\bibitem{blog} G. Kalai.
\href{https://gilkalai.wordpress.com/2026/10/07/intersection-homology-and-combinatorics/}{Intersection homology and combinatorics}. Section 3, October 7, 2026.
\bibitem{kn} S. Klee and I. Novik.
\href{https://arxiv.org/abs/1102.0542}{Centrally symmetric manifolds with few vertices}.
\emph{Adv. Math.} 229 (2012), 487--500.
\bibitem{icm} I. Novik.
\href{https://doi.org/10.4171/ICM2022/43}{Face numbers: the upper bound side of the story}.
\emph{Proceedings of the International Congress of Mathematicians 2022}, Vol.~6, pp.~4622--4644.
\end{thebibliography}
\endgroup
\end{document}